\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Sharp quadratic rounding on matroids}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  We give two deterministic rounding algorithms for matroids.
Given a fractional basis $x$ of a matroid of rank $k\ge1$, the first
constructs a distribution on bases with marginals $x$. For any
weights, the variance of the total is at most that under $k$
independent draws with replacement using probabilities $x_i/k$.
The same law preserves at least $1-1/k$ of every negative-type
dispersion objective in expectation, a sharp guarantee against
the fractional relaxation.

Given a fractional independent set, the second algorithm designs
pairwise independent activations with those marginals and a rule
for selecting an independent set of active items. Each item of
positive marginal is selected with probability $3/4$ conditional
on activation. We characterize all feasible small changes in
selection probabilities and realize them under one activation law.
On the positive support, only parallel classes of total marginal
one and largest marginal one half impose restrictions.
This gives all equality cases for the pairwise independent
correlation gap of weighted matroid ranks.

Both algorithms run in polynomial time for rational inputs and
an independence oracle. On $n$ items both use at most $n^2/2+O(n)$
outcomes, with sharp leading constant.

\end{abstract}

\section{Choosing one from each pair}
There are $k$ pairs of items and exactly one slot per pair.
Every item has fractional value one half. If we must fill every
slot, we can draw one fair winner from each pair. For any assigned
item values, the variance of their sum comes entirely from
differences within pairs. Drawing $k$ times with replacement
from all $2k$ items adds variation between pairs.

Now ask for arrivals that look independent in every pair of
coordinates. A slot then sees no arrivals a quarter of the time.
We can keep a fair winner whenever it has an arrival. Each item
is kept three quarters of the time conditional on arriving.

We give deterministic algorithms for both guarantees on arbitrary
matroids. Their common step rounds a quadratic objective by fixing
one item at a time. The distribution we use to prove that a good
choice exists can have exponentially many bases. Neither algorithm
needs to enumerate them.

Let \(M\) be a matroid on \(n\) elements. Write \(P\) and \(B\) for the convex hulls of the indicators of independent sets and bases respectively. Identify a set with its indicator in vector expressions. The input provides an independence oracle. Numerical input is rational. Polynomial time includes bit costs and oracle calls. An output distribution is a list of outcomes and rational probabilities.

\begin{statementblock}{Theorem}{main}{Two short distributions}

There are deterministic polynomial-time algorithms for the following tasks.

\begin{itemize}
\tightlist
\item
  Given \(x\in B\) for a matroid of rank \(k\ge1\), return a random basis \(X\) with \(\mathbb E X=x\) and

  \[     \operatorname{Cov}(X)\preceq D_x
          :=\operatorname{diag}(x)-xx^\top/k.                 \tag{1}\]
\item
  Given \(x\in P\), return a joint distribution of a pairwise independent random set \(S\) of marginals \(x\) and an independent set \(I\subseteq S\) with

  \[                    \mathbb E I=3x/4.                       \tag{2}\]
\end{itemize}

Both lists have at most \(1+2n+\binom n2\) entries. The leading coefficient \(1/2\) is sharp for both tasks, even on the same inputs. The order on symmetric matrices means that the difference is positive semidefinite.

\end{statementblock}

\textbf{Who can do better?}
Return to the pairs. Giving one member more than three quarters
forces us to give the other less. On a general matroid the same
obstruction occurs in a parallel class of total mass one whose
largest marginal is one half. These classes account for every
local restriction on selection probabilities. One can choose the
arrival law first and decide later how to allocate every sufficiently
small change. This also identifies all equality cases for weighted
rank.

Here is why we test the original classes. Take a rank-two matroid
on four items with just one parallel pair. Give each item marginal
$1/2$ and activate independently. If the pair is hit, take one
of its active members uniformly, then one of the other active
items uniformly if possible. If the pair is missed, take all
active items. Each member of the pair is selected with probability
$3/8$. Each remaining item gets
$(3/4)(3/8)+(1/4)(1/2)=13/32>3/8$. Contracting the first pair
would make the last two items parallel and hide this improvement.

\textbf{How the two problems meet.}
In the first problem the variance test is specified by the reader.
In the second, a linear program attempting to separate the desired
moments from the available ones produces a quadratic test for us.
Its curvature can have either sign. We move the fractional point
until the same rounding calculation applies or a lower-dimensional
problem appears. When rounding alone is insufficient, we exploit
the derivative of the test to force one item into the output.

\textbf{Dispersion.}
Cevallos, Eisenbrand and Zenklusen~\cite[Theorem~5 and the remark
on p.~11]{diversity} round a negative-type dispersion objective
with loss $O(\log k/k)$ against a fractional relaxation. Their
uniform example gives the limiting loss $1/k$ for this comparison.
Their local search algorithm~\cite[Theorem~10]{local} gives
$O(1/k)$ loss against the integral optimum. Our single-objective
algorithm reaches the limiting coefficient against the fractional
solution. It uses convex optimization and makes no claim of matching
the speed of local search.

Rezazadeh~\cite[Sections~2--3]{rez} also compares conditional
marginals, for edge coverage with a supplied matrix of pair
moments. Our input contains no pair moments. The conditional
means serve only as witnesses to the value of reoptimizing on
a contraction.

\textbf{Prescribed moments.}
The rank-one lottery has its roots in the sharp probability bound of
Ramachandra and Natarajan~\cite[Lemma~2.1 and Proposition~2.5]{union}.
Their ratio conjecture~\cite[Conjecture~1]{rn} fails for general
monotone submodular functions~\cite{counter,dimension}. Their earlier
version~\cite[Theorem~29]{rnv2} gives a stronger ratio for a uniform
matroid with identical marginals. Our paired example shows why
this stronger ratio cannot hold across matroids of the same rank.
The joint selection rule is offline. Dughmi~\cite[Theorem~3.6]{dughmi}
characterizes balanced selection under a given law by inequalities
for all weighted ranks. For a prescribed pairwise independent law
there is no constant guarantee in general, even offline~\cite{limits}.
See also Gupta et al.~\cite{contention} for guarantees under
additional structure. Here we design the law subject to the moment
constraints. The strict test in (8a) constructs one law supporting
all nearby permitted changes. Once the equality cases are known,
separation alone can explain why strict improvement is possible.
It leaves the problem of finding the required outcomes.

\textbf{Tools and reading guide.}
The basis polynomial input is log concavity~\cite[Theorem~4.2]{basis}.
Strictness for simple matroids is known~\cite[Theorem~1.1]{strict}.
These results already give a basis law with the required covariance.
Moment compression alone gives a short list if one starts with
all its probabilities. Fitting approximate external fields by
randomized algorithms~\cite[Lemma~6.4]{fitting} is another way
to approach the distribution. We need exact marginals and a
one-sided matrix bound. We obtain them by finding a rational list
directly, using a quantitative bound on strictness.
We use the rational ellipsoid method~\cite{gls}, including exact
convex quadratic optimization~\cite{qp,diversity} and feasibility
with a known inner radius. For the linear system (8a) we need
the exact strong separation theorem~\cite[Theorem~6.4.9]{gls}
even when a subsystem has empty interior. Recovery from actual
outcomes follows
the principle illustrated by Jiang and Leyton-Brown~\cite[Algorithm~2]{exact}.

After the first rounding lemma the proof divides. Readers interested
in pairwise independence can stop after the classification of
selection probabilities. Readers
interested in simultaneous dispersion guarantees can skip from
the rounding lemma to the quantitative margin.

The final section uses the edge characterization of integral
polymatroids~\cite[Section~1.4]{baker}. Even on the grid of thirds,
testing two coordinates at a time forces this geometry.

\section{What each distribution guarantees}\label{sec:1}

The right hand side of (1) is the covariance of the vector of counts in \(k\) independent draws with replacement, each with probabilities \(x/k\). Thus imposing feasibility need not increase the variance of any linear statistic relative to this benchmark. The list can be chosen before the statistic is known.

A symmetric zero-diagonal matrix \(H\) is of negative type if \(u^\top H u\le0\) whenever \(\mathbf1^\top u=0\). In particular \(H_{ij}\ge0\) by testing \(e_i-e_j\). Write \(h(z)=z^\top H z/2\). Since both covariance matrices annihilate \(\mathbf1\), (1) gives

\[ \mathbb E h(X)
   =h(x)+\tfrac12\operatorname{tr}(H\operatorname{Cov}(X))
   \ge h(x)+\tfrac12\operatorname{tr}(H D_x)
   =(1-1/k)h(x).\]

This holds for every such \(H\) simultaneously. A linear term can be added with no loss. For the uniform matroid with all off-diagonal distances one, \(x_i=k/n\) gives ratio \((1-1/k)n/(n-1)\) for every basis. Thus the coefficient is best possible uniformly in \(n\). This is a statement about the relaxation. The example itself is easy to optimize integrally.

For (2), the pairwise independence pertains to activation, not selection. A distribution on bases generally cannot have pairwise independent bits, since a fixed sum of such bits has variance zero. The algorithm chooses the activation law. Two parallel items with marginals \(1/2\) force both to be absent with probability \(1/4\), so no larger universal coefficient is possible.

For nonnegative weights \(w\) write \(r_w(S)\) for the largest weight of an independent subset of \(S\). For arbitrary \(p\in[0,1]^n\), the best expectation of \(r_w\) at marginals \(p\) is \(\max\{w^\top y:y\in P,\ y\le p\}\). Taking the marginals of an optimal subset proves one inequality. Conversely, sample an independent set of marginals \(y\) and add missing items with independent coins to reach \(p\). To achieve at least three quarters of this optimum under pairwise independence, optimize the same linear program, apply (2) at \(y\) and augment \(S\) with independent coins. The conditional addition probability for a missing item is \((p_i-y_i)/(1-y_i)\) if \(y_i<1\). This preserves pairwise independence. One may keep \(I\), and compress the list after each coin as described below.

\subsection{Why a quadratic list can be necessary}\label{why-a-quadratic-list-can-be-necessary}

Use \(t\) classes of \(t\) items each and require one winner in each class. Here \(n=t^2\) and \(x\) has positive entries summing to one within each class. Under (1) the winners from distinct classes must be pairwise independent. To see this, write \(L=D_x-
\operatorname{Cov}(X)\succeq0\). For a vector \(u\) supported on one class with \(u^\top x=0\), both variance expressions equal \(\sum_i x_i u_i^2\). Thus \(Lu=0\), and \(\operatorname{Cov}(X)u=D_xu\) vanishes on every other class. Each item indicator differs by a constant on bases from such a centered statistic. This proves the independence assertion.

Ignore the last item of each class. In both (1) and (2) we must match all the remaining marginals and all pair products across different classes. There are

\[           d=t(t-1)+\binom t2(t-1)^2\]

such moments. They are distinct monomials in the free marginals. Together with the constant they are linearly independent on the open product of simplices. A list of at most \(d\) outcomes puts the moment vector on one of finitely many proper affine hyperplanes in dimension \(d\). Their defining polynomials cannot cover this open domain, so rational inputs requiring at least \(d+1\) outcomes exist. Here \(d/n^2\to1/2\).

Even polynomial input lengths suffice. There are at most \(2^{nd}\) ordered lists of \(d\) binary outcomes, allowing repetitions. Use a grid of \(2^{nd+2}\) distinct rational values in \((0,1/t)\) for every free marginal. Each nonzero polynomial of degree at most two vanishes on at most the fraction \(2/2^{nd+2}\) of the grid by the polynomial root bound. Take the values equally spaced so their common denominator has polynomial bit length.

\section{A deterministic choice on a contraction}\label{sec:2}

\begin{statementblock}{Lemma}{round}{Round one objective}

For \(x\in B\), a negative-type matrix \(H\) and any affine function \(l\), one can find a basis \(X\) satisfying

\[        l(X)+h(X)\ \ge\ l(x)+(1-1/k)h(x)                     \tag{3}\]

using at most \(n^2\) convex quadratic optimizations over matroid base polytopes. In particular one can first maximize \(h\) over \(B\) and attain the sharp rounding factor for max-sum diversity.

\end{statementblock}

\subsection{A distribution used only in the proof}\label{a-distribution-used-only-in-the-proof}

There exists a basis law of mean \(x\) satisfying (1). For a point in the relative interior, maximize entropy with the given marginals. A full-support feasible law exists by mixing in a sufficiently small uniform component. The entropy maximizer has full support by the infinite inward derivative at zero. Stationarity gives probabilities proportional to \(\prod_{i\in X}z_i\) for positive \(z_i\).

Write \(C\) for its covariance. By the log concavity of the matroid basis polynomial on the positive orthant, its log Hessian conjugated by \(\operatorname{diag}(z)\) is negative semidefinite. Differentiation identifies that matrix with \(C-\operatorname{diag}(x)\). Since \(C\mathbf1=0\), subtracting the \(x\)-weighted mean from a test vector gives \(C\preceq D_x\). Boundary points follow by compactness. No step of the algorithm evaluates the weights or the polynomial.

\subsection{Pay only for the pairs still undecided}\label{pay-only-for-the-pairs-still-undecided}

Suppose \(k\ge2\). Pick a uniform member \(i\) of the random basis. Its probability is \(x_i/k\). Given \(i\), let \(y_i\) be the mean indicator of the remaining \(k-1\) items. It lies in the base polytope of \(M/i\), the contraction by \(i\), with a zero inserted at coordinate \(i\). Discard zero marginals in this calculation. Put

\[  A=\operatorname{diag}(x),\quad L=D_x-C,\quad
  T=\mathbb E[XX^\top]-A=(1-1/k)xx^\top-L .\]

The \(i\)th column of \(T\) is \(x_i y_i\). In particular

\[ \mathbb E_i[e_i y_i^\top]=T/k,\qquad
 \mathbb E_i[y_i y_i^\top]=T A^{-1}T/k
       =(1-1/k)^2xx^\top+L A^{-1}L/k.\]

For a candidate first item \(i\) and residual vector \(y\), consider

\[   F_i(y)=l(e_i+y)+e_i^\top H y+
                 \frac{k-2}{k-1}h(y).\]

All pairs meeting \(i\) now have full credit. Substitution, using \(\mathbb E_i[e_i+y_i]=x\), yields

\[ \mathbb E_i F_i(y_i)-l(x)-(1-1/k)h(x)
 =-\frac1k\operatorname{tr}
   \left[H\left(L-\frac{k-2}{2(k-1)} L A^{-1}L\right)\right].   \tag{4}\]

Since \(0\preceq L\preceq A\), we have \(L A^{-1}L\preceq L\). The matrix paired with \(H\) is at least \(L/2\) and annihilates \(\mathbf1\). Thus (4) is nonnegative.

For each possible first item maximize \(F_i\) on the contraction and keep the best of these choices. Equation (4) shows this choice pays the bound in (3). Recurse only on the chosen contraction, adding \(e_i^\top H y\) to the affine part. At rank one choose the best singleton. This proves (3).

For implementation one may consider every nonloop. Each objective is concave on the fixed-sum hyperplane. Eliminate one variable to use rational convex quadratic programming with a separation oracle. Rank inequalities admit polynomial separation by submodular minimization of rank minus a modular function. All coefficient lengths are polynomial. In particular the objective after fixing a set \(J\) uses exactly the original entries between \(J\) and its complement as linear rewards. The previous optimizer need not be encoded in the new objective.

\section{How to answer an arbitrary quadratic}\label{sec:3}

For the activation problem, define the loss \(\ell(S)=w^\top S-r_w(S)\) for \(w\ge0\). Consider any multilinear quadratic \(Q\), including constant and linear terms. Its value at \(x\) is its expectation on any pairwise independent law of those marginals. We seek just one set. It need not have the desired marginals.

\begin{statementblock}{Lemma}{response}{Find one set}

Given \(x\in P\), \(Q\) and \(w\ge0\), one can find in deterministic polynomial time a set \(S\) with

\[      Q(S)-\ell(S)\ \ge\ Q(x)-w^\top x/4.                    \tag{5}\]

The set may be empty, and its rank is unrestricted.

\end{statementblock}

\subsection{Reduce the ground set}\label{reduce-the-ground-set}

Write \(f(z)=Q(z)-w^\top z/4\). We may move \(x\) within \(P\) without decreasing \(f\). A zero coordinate allows deletion. Suppose that a nonempty proper set \(A\) is tight, meaning \(x(A)=r(A)\), where \(r\) is matroid rank. Put \(O=E\setminus A\). Then \(x_A\) is feasible for the restriction to \(A\) and \(x_O\) for the contraction by \(A\), by subtracting the tight equality. For any two sets in the parts the sum of their losses bounds the combined loss from above. Indeed one can extend the chosen independent subset in \(A\) to a basis of \(A\) before adjoining an independent set of the contraction.

First apply (5) on \(A\) to \(Q(\,\cdot\,,x_O)\) and obtain \(S_A\). Then apply (5) on \(O\) to \(Q(S_A,\,\cdot\,)\). Adding the two guarantees cancels \(Q(S_A,x_O)\) and proves (5) for the union. Both calls have disjoint smaller grounds. An empty ground is trivial.

If no proper constraint is tight and \(x(E)<r(E)\), move along a coordinate to the better endpoint of the feasible interval. The objective is affine there. This either reduces the ground as above or makes the total tight. From now on put \(k=r(E)\) and \(x(E)=k\). We handle rank one separately below.

\subsection{Find the useful curvature}\label{find-the-useful-curvature}

Let \(H\) be the Hessian of \(Q\), which has zero diagonal. If there is a zero-sum direction \(v\) with \(v^\top H v>0\), move to the better endpoint on that line. Convexity ensures no decrease. Since all proper constraints and nonnegativities were slack, this gives a proper tight set or a zero. Otherwise maximize \(f\) over the base polytope by convex quadratic programming. Again split or delete if possible. Only a relative interior optimum with all zero-sum directions locally feasible remains. At that point

\[             \nabla Q(x)=w/4+\lambda\mathbf1.\]

Shift the constant of \(Q\) so \(Q(x)=W/4\), where \(W=w^\top x\). We now need a nonnegative left side in (5). Set \(m=x^\top Hx/(2k)\). If \(Q(0)\ge0\), use the empty set. If \(m\le W/4\), apply (3) to \(Q\) to find a basis of value at least \(Q(x)-m\ge0\). Otherwise

\[             0>Q(0)=k(m-\lambda),\quad \lambda>m>W/4.        \tag{6}\]

\subsection{Force a cheap item}\label{force-a-cheap-item}

For \(k\ge3\), choose \(i\) with \(w_i\le W/k\) and \(x_i>0\). Forcing \(i\) into an eventual answer costs at most its weight if it was absent. Define the new quadratic

\[     Q'(z)=Q(z\text{ with }z_i=1)-w_i(1-z_i).\]

At \(x\) the increase is \((1-x_i)(\lambda-3w_i/4)\ge0\). For every set \(T\),

\[     Q(T\cup\{i\})-\ell(T\cup\{i\})\ge Q'(T)-\ell(T).\]

The key is that \(Q'\) has no interaction involving \(i\). Along \(e_i-e_j\) for any \(j\ne i\), the new objective is affine. Choose the better endpoint, which again gives a proper tight set or a zero. Solve the smaller problems for \(Q'\) and force \(i\) only when returning the answer. This never samples a law optimizing the original loss.

\subsection{A small lottery}\label{a-small-lottery}

The remaining ranks admit explicit test distributions. A test may change the marginals because we are proving (5) for just one set. We first give a lottery that does preserve them.

On a group of items of total mass \(c>0\), let \(\theta=\max\{\max_i x_i,c-1\}\), where \(c\le4/3\). With probability \(\theta^2\) sample independently at \(x_i/\theta\). With disjoint unconditional probabilities \((1-\theta)x_i\) take the singleton \(i\). Otherwise take nothing. The probabilities fit since \(c\le1+\theta\). This matches all first moments and all distinct pair products.

A subgroup of mass \(y\) is hit with probability

\[    (1-\theta)y+\theta^2
        \left(1-\prod_{i\text{ in subgroup}}(1-x_i/\theta)\right).\]

If \(\theta\) is a largest marginal, the bracket is at least \(y/c\). It is one if a largest item belongs to the subgroup. Otherwise it is at least \(1-\exp(-y/\theta)\ge y/(\theta+y)\) and \(\theta+y\le c\). Thus the hit probability is at least \((1-\theta+\theta^2/c)y\ge (1-c/4)y\). If \(\theta=c-1\) the singleton term alone suffices because \(2-c\ge1-c/4\). Ignore empty groups.

Integrating the hit bounds over the upper level sets of \(w\) gives an expected maximum weight of at least \((1-c/4)\) times the group\textquotesingle s fractional weight. In rank one with total mass one, this proves (5) in expectation. The rank-one case works at any point with total mass at most one.

\subsection{Rank two with no dominant item}\label{rank-two-with-no-dominant-item}

Suppose (6) holds in rank two and \(\max x_i\le2/3\). Sample independently at \(3x/2\). We have

\[       Q(3x/2)=W/4+(W/4+2\lambda)/2+m/2>3W/4.\]

Let \(G(t)\) denote the expected weighted rank at independent marginals \(tx\). Then \(G'(t)\ge W-G(t)\) on \([0,3/2]\). Indeed each partial derivative is the expected gain of inserting the item with that item initially absent, at least its expected gain in the actual sample. Weight these gains by \(x_i\) and average over any independent set of marginals \(x\) drawn independently of the sample. By submodularity the sum dominates the gain of adjoining the whole independent set. Monotonicity gives the claim. Here weighted rank is submodular by integrating ordinary ranks on weight prefixes. Thus \(G(3/2)\ge(1-e^{-3/2})W\ge3W/4\). The expected loss is at most \(3W/4\), as required.

\subsection{Rank two with a dominant item}\label{rank-two-with-a-dominant-item}

Let \(x_i=a>2/3\) be largest. Its parallel class \(A\) has mass \(1-\delta\), with \(0\le\delta\le1-a\), and the other items \(O\) have mass \(1+\delta\). A proper tight set or a zero has already been handled, so \(a<1\). Use independent lotteries on \(A\) and \(O\). The best item of each nonempty part can be taken together.

The guarantee on \(O\) falls short of three quarters by at most \(\delta(W-a w_i)/4\). On \(A\), every weight prefix containing \(i\) has hit probability exceeding three quarters of its mass by at least

\[       a^2+(1/4-a)(1-\delta)=(a-1/2)^2+(a-1/4)\delta .\]

Other prefixes have no deficit. The initial expected value of \(Q(S)-\ell(S)\) is therefore at least

\[       (a-1/2)^2 w_i+\frac{\delta}{4}((5a-1)w_i-W).           \tag{7}\]

This can be negative. Whenever \(i\) is absent, insert it with probability \(\delta/(1-a)\). The total probability of insertion is exactly \(\delta\).

Conditional on absence, pairwise independence leaves all other marginals unchanged. Thus the conditional expected gain in \(Q\) upon insertion is \(w_i/4+\lambda\). Loss can increase only if \(i\) is spanned, and then by at most \(w_i\). Spanning requires another member of \(A\) or at least two members of \(O\). Its conditional probability is at most \(1-\delta-a+(1+\delta)/2\). Using (6), the net gain in expectation is at least

\[                \frac{\delta}{4}(W-(5-4a-2\delta)w_i).\]

Adding to (7) cancels \(W\) and leaves at least \((a-1/2)^2 w_i+\delta(9a-6+2\delta)w_i/4\ge0\).

\subsection{Recover one set and bound the computation}\label{recover-one-set-and-bound-the-computation}

The low-rank tests are polynomial mixtures of product laws, including the branch forcing \(i\). Choose a component of at least average value and fix its bits by conditional expectation. For rank two, on each weight prefix compute the probabilities of hitting zero or one parallel class from independent class miss probabilities. The expected rank on the prefix is twice the probability of hitting at least two classes plus the probability of hitting exactly one. This evaluates all conditional losses by the greedy formula. Quadratic expectations use only first and second moments.

There are at most \(2n-1\) nonempty recursive calls. Each performs a bounded number of line moves and convex programs before reducing the ground set or stopping. Tight proper sets can be found by minimizing \(r(A)-x(A)\) with one prescribed element inside and one outside, over all ordered pairs. Line endpoints are rational linear programs. A positive direction can be obtained by rational symmetric elimination on the zero-sum space.

For clarity, polynomially many exact operations alone would not suffice to bound bit costs. Throughout the recursion the Hessian is a principal submatrix of the input with some rows and corresponding columns zeroed. Directions thus have polynomial encoding independent of the current linear coefficients. Use a common denominator for the input data and all live coefficients. At a line endpoint its length increases by at most the bit length of a direction sum after clearing direction denominators. At a concave maximum, collect the zero coordinates and a spanning list of tight equalities. To do this, for each element take the smallest tight set containing it, testing exclusion of each other element by constrained submodular minimization. These sets exist on the base polytope. Tight sets are closed under union and intersection by submodularity. Their indicators are spanned by the minimal sets just found, since every tight set is their union and any proper intersection in an irredundant union is smaller, allowing induction on size. Intersect these equalities and the polytope with stationarity along their common null space. All points of this intersection maximize, since the quadratic is constant there. A vertex is determined by linear equations with coefficient matrix depending only on rank constraints and the current Hessian. Cramer\textquotesingle s rule thus adds only polynomially many denominator bits. An exact optimizer returned in the interior of that intersection can be replaced by such a vertex using linear programming. Restriction with a fractional argument adds only Hessian times that argument to the linear term. Constants can be discarded at each call since (5) is invariant under shifts. Consequently the common denominator for the coordinates and linear coefficients grows by only a polynomial number of bits overall. Their magnitudes are bounded by repeated addition of input coefficients times coordinates in \([0,1]\). This proves the response lemma.

\section{From a single answer to an exact activation law}\label{sec:4}

For an outcome \((S,I)\) form the vector

\[       v(S,I)=\big((S_i)_i,(S_iS_j)_{i<j},(I_i)_i\big).\]

Here \(I\) can be any independent subset of \(S\). Set \(b=(x_i,x_ix_j,3x_i/4)\) in the same order. A convex decomposition of \(b\) gives exactly (2).

Given a linear functional on these vectors, write the part on \(S\) as \(q(S)\) and replace the coefficients on \(I\) by their positive parts \(w\). Apply (5) with \(Q(z)=q(z)+w^\top z\). For the returned \(S\), take an independent subset of maximum weight by greedy, omitting items with nonpositive original coefficient. The functional at this outcome is at least

\[                q(x)+3w^\top x/4,\]

which is at least its value at \(b\).

To see why this suffices algorithmically, query the ellipsoid method on the impossible inequalities

\[         u^\top (b-v)\ge1\qquad\text{for every outcome }v.   \tag{8}\]

At each query the preceding procedure returns a violated inequality. Only polynomially many are needed to make the collected system infeasible. Indeed, any feasible subsystem has a solution of norm at most \(2^p\) for a polynomial \(p\) in the dimension and bit bound, by the basic solution bound after splitting signs. Doubling it gives slack at least one everywhere, hence a ball of radius at least \(1/(1+\max_v\|b-v\|)\) inside the box of radius \(2^{p+2}\). The ellipsoid volume bound excludes such a ball after polynomially many cuts. Thus the collected outcomes already contain \(b\) in their convex hull by strict separation. Solve the resulting explicit linear program and take a basic solution. The support size is at most \(1+2n+\binom n2\).

More generally, whenever a polynomial list is to be compressed, keep the desired coordinates as rows of a matrix, including a constant row. A basic solution for the same averages uses at most as many columns as rows. In the independent augmentation following (2) take one coin at a time, keeping the first and second moments of the current set and the selected marginals. The new moments are computed directly from the previous ones. Products of at most \(n\) input coin probabilities have polynomial bit length, and each compression uses a zero-one matrix. This completes the activation algorithm.

\section{Exactly which items can improve?}\label{sec:5}

Suppose that two parallel items each have activation probability one half. Selection can favor either one, but their total selection probability cannot exceed three quarters. We show that these and their rank-one variants are the only local constraints, even if the activation law must be fixed before the desired change is known.

Delete items of zero marginal, so there are no loops. Fix \(x\in P\). Call a maximal parallel class \(C\) \textbf{tight at one half} if

\[                   x(C)=1,\quad \max_{i\in C}x_i=1/2 .\]

Let \(\mathcal C\) be these classes, \(F\) the items outside them, and \(b_I=3x/4\). A selection vector is the vector of unconditional probabilities of being selected.

\begin{statementblock}{Theorem}{selection}{One activation law for nearby selections}

In deterministic polynomial time we can choose a pairwise independent activation law of marginals \(x\) and a rational \(\epsilon>0\) such that, for every \(\|y-b_I\|_\infty\le\epsilon\), a selection vector \(y\) is attainable under that same law if and only if

\[                      y(C)\le3/4\qquad(C\in\mathcal C).\]

These inequalities hold under every admissible activation law. For rational \(y\) a selection rule can be computed in polynomial time. The activation law needs at most \(1+2n+\binom n2\) atoms.

\end{statementblock}

In particular we can improve every item of \(F\) at once while leaving all others at three quarters conditional on activation. The size of the improvement may depend on the input.

\subsection{A strict answer to a quadratic test}\label{a-strict-answer-to-a-quadratic-test}

First consider positive weights \(w\) on all remaining items. Call the data exceptional if the matroid is a direct sum of rank-one classes tight at one half, with constant weight within each class. We show how to obtain \textbf{strict} inequality in (5) for every \(Q\) unless the data are exceptional.

Suppose first there is no nonempty proper tight rank constraint. As before put \(f(z)=Q(z)-w^\top z/4\) and \(W=w^\top x\). Whenever a feasible small step increases \(f\), apply (5) at the better point. A nonzero first derivative or a positive second derivative along a locally two-sided direction gives such a step. Use the better endpoint for positive curvature, or maximize the one-variable quadratic on the feasible interval otherwise.

If the total rank constraint is slack, the only case left has zero gradient and negative semidefinite Hessian for \(f\). Its diagonal is zero, so \(f\) is constant. Any singleton gives strict inequality. On a tight total of rank one, the lottery already gives strictness unless the data are exceptional. Indeed with \(\theta=\max_i x_i\) its full hit probability is \(1-\theta+\theta^2\). Every proper nonempty subgroup of mass \(s\) has hit probability strictly above \(3s/4\). For a subgroup containing a largest item use \(1>s\) in the bracket estimate. Otherwise use \(1-\exp(-s/\theta)>s/(\theta+s)\). Integrate over weight prefixes.

For a tight total of rank \(k\ge2\) we are left with stationarity and negative type on the base hyperplane. Normalize \(Q(x)=W/4\). If \(Q(0)>0\) or \(m<W/4\) we already have a strict answer by the empty set or (3). Otherwise \(\lambda\ge m\ge W/4\) as in (6). Let \(a=\max_i x_i<1\) and \(u=1/a-1\). Use (2) at \(x\) and the independent additions following (2) to reach \((1+u)x\), keeping the selected set. The expected value of \(Q(S)-\ell(S)\) is at least

\[ Q((1+u)x)-(1+u)W+3W/4
        = u(k\lambda-3W/4)+u^2km
        \ge uW(k/a-3)/4.\]

Thus if \(k>3a\) the best set in the compressed list suffices. Otherwise \(k=2\) and \(a\ge2/3\). Repeat the dominant-item test including the endpoint \(a=2/3\). The lottery allows total mass \(4/3\), and the weak inequalities for \(\lambda,m\) still leave the strictly positive term \((a-1/2)^2 w_i\).

\subsection{Recover parallelism after contraction}\label{recover-parallelism-after-contraction}

For a tight proper nonempty set split into restriction and contraction as in (5). Both have positive marginals, so neither has loops. If either part is nonexceptional, use the strict answer there and the ordinary answer on the other side in the same telescoping argument. Exceptionality can be checked by testing pairs for independence and counting classes against rank.

Suppose both parts are exceptional. Their rank-one classes then admit every transversal as a basis of the original matroid. If these data are not exceptional, some pair from one class must be independent in the original matroid. Indeed if each class remains parallel, the transversals and their subsets describe all independent sets.

Draw independent rank-one lotteries on the classes. Each is empty with probability \(1/4\). Keeping the best item from each nonempty class gives expected weight \(3W/4\). On the event that the indicated pair is present and all other classes are empty, take both instead. This adds the common weight of their class on an event of positive probability. Pairwise independence gives \(\mathbb E Q(S)=Q(x)\), so the strict answer follows.

For the algorithm use conditional expectation on the score \(Q(S)-w^\top S\) plus the weights of the hit classes and the extra reward on that event. This score is at most \(Q(S)-\ell(S)\). Expose the lottery component of one class and then its independent bits before proceeding to the next class. A conditional hit, miss or joint presence of the indicated pair uses only a sum over one class\textquotesingle s components. Different classes remain independent. The expected quadratic uses singles and pairs. Thus no product list of all classes is needed.

Only one branch of a split needs strict recursion. Until its terminal step, this branch only substitutes fractional inputs or indicators in the quadratic. The final improving line step can use a coordinate or a coordinate difference for a nonzero derivative and rational elimination for curvature. All remaining calls are ordinary polynomial algorithms on polynomial-length data. This proves the strict assertion.

\subsection{One improvement for all unrestricted items}\label{one-improvement-for-all-unrestricted-items}

If \(F\) is empty, use (2). Otherwise use the outcome vectors \(v\) and target \(b\) of (8). Let \(d\) vanish on the activation moments and equal the indicator of \(F\) on the selection coordinates. We seek \(b+t d\) for some \(t>0\). The following system tests whether a supporting hyperplane blocks the move:

\[           u^\top d\ge1,\qquad
           u^\top(v-b)\le0\quad\text{for every outcome }v.    \tag{8a}\]

Given \(u\) satisfying the first inequality, use the functional from (8). If any selection coefficient is negative, dropping it as before already gives strict gain since all \(x_i>0\). Otherwise the nonnegative weights include a positive weight on \(F\). Restrict to their positive support, averaging the quadratic over independent bits of the other marginals. The restriction cannot be exceptional. A class of mass one there already contains every item parallel to it, since \(x\in P\) and all marginals are positive. Use the strict answer on the restriction and fix the omitted bits by conditional expectation. Their weight is zero, so this yields \(u^\top(v-b)>0\).

Use exact rational linear feasibility from strong separation, including lower-dimensional polyhedra, on (8a). All possible rows have a common polynomial encoding bound. Keep the returned outcomes. The collected system is itself infeasible. To see this, a feasible system of just those rows would admit exactly the same oracle transcript, since each answer separates by an actual retained row. One may require the feasibility algorithm to check a proposed point with the oracle before returning it. It could never accept a point on this transcript. The polynomial oracle bound and correctness for the collected system would then be contradicted. This use of exact feasibility avoids assuming a uniform lower bound on the strict gain.

By the finite cone alternative, \(d\) is a nonnegative combination of the collected \(v-b\). Divide by the sum of coefficients to get a convex combination with mean \(b+t d\) for positive \(t\). Solve the explicit rational linear program and compress as in (8). This proves the simultaneous improvement with polynomial encoding length.

\subsection{Keep the activation law fixed}\label{keep-the-activation-law-fixed}

Consider \(C\in\mathcal C\) and choose \(h\in C\) of marginal \(1/2\). Conditional on its absence, the other items have total expected count \(1/2\) by pairwise independence. Thus the class is hit with probability at most \(3/4\). The improved selection already uses this much, hence selects one item whenever the class is hit. On absence of \(h\) at most one other member can be active, since the conditional union bound is tight.

For a nonempty proper \(T\subset C\) put \(s=x(T)\). Its hit probability satisfies

\[ \Pr(S\cap T\ne\varnothing)\ \ge\
 \begin{cases}
       1/4+s/2,& h\in T,\\
       s-\sum_{\{i,j\}\subseteq T}x_ix_j,& h\notin T .
 \end{cases}                                                   \tag{8b}\]

The first line is exact by the conditional disjointness just proved. The second is the first two terms of inclusion-exclusion. Each exceeds \(3s/4\). The respective surpluses are at least \((1-s)/4\) and \(\sum_{i\in T}x_i^2/2\), using \(s\le1/2\) in the second case.

The possible selection probabilities within this class are all nonnegative vectors whose sum over each subset does not exceed its hit probability. Indeed send the required mass from each item to outcomes in which it is active, with capacity at the outcome equal to its probability. The cut conditions for this flow are exactly those inequalities. Given the outcome, select an item according to its routed mass, possibly selecting none. This can be done separately in every such class. Replacing a selected item by a parallel one preserves independence.

Let \(p\) be the smallest positive marginal. We may take \(\epsilon=\min\{t,p^2/(4n)\}\), omitting \(t\) when \(F\) is empty. The empty ground is trivial. All proper subset inequalities now hold throughout the box by (8b), the full class inequalities hold by hypothesis, and the remaining items can be thinned to their targets. This proves the local selection theorem. The flows use only the listed outcomes. If a joint list is desired, each class replacement or thinning can be followed by compression preserving each activation atom\textquotesingle s mass and all selection marginals.

Both lines of (8b) can even be tight for all subsets at once. On the class put mass \(1/4\) on the empty set and \(x_j/2\) on each singleton \(j\ne h\). With \(h\) present give the triple \(\{h,i,j\}\) mass \(x_ix_j\) for each pair outside \(h\) in the class, the pair \(\{h,j\}\) mass \(x_j^2\), and the remaining mass to \(h\) alone. The masses with \(h\) and another item sum to at most \(1/4\) by counting the other items. Singles and pairs have the stated moments. The non-\(h\) items never occur three at a time, and the flow test permits the baseline. Thus even for one class no larger simultaneous subset bounds are forced by baseline attainment.

\subsection{Equality for weighted rank}\label{equality-for-weighted-rank}

Here is a quantitative form of the gain for \(x\in P\). On the positive support of \(x\) let \(K\) be the cone of nonnegative combinations of the class indicators \(\mathbf1_C\), \(C\in\mathcal C\). The single activation law just constructed satisfies, for every \(w\ge0\),

\[        \mathbb E r_w(S)\ge
        \tfrac34 w^\top x+\epsilon\min_{v\in K}\|w-v\|_1 .     \tag{8c}\]

Indeed, increase every selection marginal outside the classes by \(\epsilon\). In each class sort the weights. Transfer \(\epsilon\) from each item in the lower half to its partner in the upper half, leaving the middle item unchanged for odd size. The gain on the class is \(\epsilon\) times the sum of distances to a median, the minimum over constant weights. The local theorem realizes all these changes at once. Conversely a weight vector in \(K\) gives exactly the baseline by the full class bounds. The same law thus improves every nonexceptional weight vector, even when the weights are revealed after the law is fixed.

For a nonnegative weight vector and arbitrary activation marginals, delete loops, zero weights and zero marginals. This preserves both optima by independent extension. The best pairwise independent expected weighted rank equals three quarters of the unrestricted optimum \textbf{exactly for the exceptional data} above, including the empty sum.

Indeed, for feasible marginals the local theorem permits a strict increase on any item of \(F\), or a transfer from a lighter to a heavier item in the same tight class. If neither is possible the classes cover the ground, and their number equals the rank since their total mass already equals that number. Hence the matroid is their direct sum. The class bounds give equality.

For arbitrary marginals use the optimal feasible vector dominated by them, as after (2). Strict gain at that vector persists under the independent additions. Otherwise its positive support is exceptional. Use independent class lotteries there. With positive probability all are empty, so any strict increase of a marginal adds positive expected weighted rank. This proves necessity.

The equality statement also holds for real inputs. Compactness extends (2), (3) and (5) to real data by approximation on the fixed rational polytopes. The strict response argument then uses the same inequalities directly, and finite separation in (8a) gives existence without an algorithm.

\section{A quantitative margin on simple matroids}\label{sec:6}

One objective is easier than a list working for every objective. If we retain a few good bases for each of finitely many tests, a small covariance error could remain in another direction. We will leave enough room in (1) to remove that error entirely.

A matroid is simple if it has no loops and no parallel pair. Let \(P_0=I-\mathbf1\mathbf1^\top/n\) be orthogonal projection onto the zero-sum space. Throughout this section \(X\) has the positive product-weight basis law and \(x=\mathbb E X\).

\begin{statementblock}{Lemma}{margin}{Spectral margin}

In a simple matroid of rank \(k\ge2\), if every basis has probability at least \(\eta>0\), then

\[       L=D_x-\operatorname{Cov}(X)\succeq
          \frac{1}{n}\left(\frac{\eta^2}{8n}\right)^{2k} P_0 . \tag{9}\]

The bound applies to every positive choice of element weights.

\end{statementblock}

\subsection{Condition on a point}\label{condition-on-a-point}

For a test vector \(u\) with \(x^\top u=0\), put \(b=u^\top L u\). We show inductively that

\[                   \|u\|_\infty\le (8n/\eta^2)^k\sqrt b .\]

Rank one on a simple matroid has only one element, so the centered test vanishes. For the induction set \(Z=u^\top X\). Condition on \(i\in X\) and let \(m_i=\mathbb E[Z-u_i\mid i\in X]\). Since \(x_i m_i=-(Lu)_i\) and \(L\preceq\operatorname{diag}(x)\),

\[                         \sum_i x_i m_i^2\le b.              \tag{10}\]

For the residual basis law in \(M/i\) define

\[ b_i=\mathbb E\left[\sum_{j\in X-\{i\}}u_j^2\mid i\in X\right]
        -\frac{m_i^2}{k-1}-\operatorname{Var}(Z-u_i\mid i\in X).\]

This is the conditional covariance deficit, nonnegative by (1) for the product-weight law. The identity \(\sum_{i\in X}(Z-u_i)^2=(k-2)Z^2+\sum_{i\in X}u_i^2\) gives

\[        \sum_i x_i b_i
          =(k-2)b+\frac{k-2}{k-1}\sum_i x_i m_i^2\le k b.  \tag{11}\]

In particular \(|m_i|\le\sqrt{b/\eta}\) and \(b_i\le k b/\eta\).

\subsection{Recover a point from a parallel class}\label{recover-a-point-from-a-parallel-class}

After contracting \(i\) merge parallel classes. The weight of a class is the sum of its element weights. Conditional on the simplified basis, choose representatives independently in proportion to their weights. This gives exactly the original conditional law. Each simplified basis still has probability at least \(\eta\). Replace each test value by its weighted class mean. The within-class variances cancel between the sum of squares and the variance of the sum in \(b_i\). Thus the simplified deficit is exactly \(b_i\). Subtracting \(m_i/(k-1)\) from every class mean centers the simplified test without changing that deficit.

By induction every class mean in every contraction has magnitude at most

\[        R=(8n/\eta^2)^{k-1}\sqrt{k b/\eta}+\sqrt{b/\eta}.\]

Fix a line \(F\), the closure of two distinct elements. For each \(i\in F\) the set \(F-\{i\}\) is one parallel class in \(M/i\). Writing \(z\) for the element weights, all the weighted means on \(F-\{i\}\) therefore lie in \([-R,R]\). The same holds on \(F\) by summing the numerator and denominator of those means separately. Consequently \(|z_j u_j|\le2R z(F)\) for \(j\in F\).

If \(|F|=2\) we already have \(|u_j|\le R\). Otherwise choose \(i\in F-\{j\}\) of weight at most \(z(F)/2\). The conditional probability of seeing \(j\) given \(i\) is at least \(\eta\), since the pair extends to a basis. It is at most \(z_j/z(F-\{i\})\). Hence \(|u_j|\le4R/\eta\). This proves the induction, since \(4(\sqrt{k/\eta}+1/\sqrt\eta)/\eta\le8n/\eta^2\). For a general \(u\) subtract \(x^\top u/k\) from all its entries. The resulting norm is at least \(\|P_0u\|_2\), and its squared Euclidean norm is at most \(n\) times the squared maximum norm. This proves (9).

\subsection{Bound the weight ratios from the input}\label{bound-the-weight-ratios-from-the-input}

Suppose all \(x_i>0\) and every nonempty proper rank inequality is slack. Let \(N\) be a common denominator of the marginals. Order elements by nonincreasing weight. For a proper nonempty prefix \(A\) the expected shortfall from \(r(A)\) is at least \(1/N\). A basis short on \(A\) can replace an outside element by an element of \(A\) by basis exchange. Fix one such improvement for each short basis. Each image has at most \(n^2\) preimages, and its probability increases by at least the ratio of the two consecutive weights at this cut. The shortfall is at most \(n\) on each basis, so each ratio is at most \(n^3N\). We may therefore take

\[           \eta=2^{-n}(n^3 N)^{-n^2}.\]

The logarithm of the reciprocal of the coefficient in (9) is polynomial in the input length. Computing the external weights themselves is unnecessary.

\section{A single finite law for every direction}\label{sec:7}

We first solve the simple case of (9) with positive marginals and no tight proper rank inequality. Write \(\sigma\) for the coefficient in (9), \(\tau=\sigma/k\), and for a basis \(X\) set

\[        z_X=X-x,\quad Y_X=D_x-z_Xz_X^\top .\]

We need a convex combination with mean \(z_X\) zero and mean \(Y_X\) positive semidefinite. We give the details of exact recovery, since a direct call to exact semidefinite programming would leave a computational assumption.

\subsection{Generate a basis against a matrix test}\label{generate-a-basis-against-a-matrix-test}

For any \(g\) of sum zero and any \(U\succeq0\) with \(U\mathbf1=0\) and \(\operatorname{tr}U=1\), one can find a basis with

\[             g^\top z_X+\operatorname{tr}(U Y_X)\ge\tau.     \tag{12}\]

Use (3) with \(H_{ij}=U_{ii}+U_{jj}-2U_{ij}\) and choose the affine part so that \(l(X)+h(X)\) equals the left hand side on the entire base hyperplane. This is possible since \(h(X)=k\sum_i U_{ii}X_i-X^\top U X\) there. At \(x\) the objective is \(\operatorname{tr}(U D_x)=h(x)/k\). The ordinary bound in (3) thus gives zero. But (4) at the first step gives at least \(\operatorname{tr}(UL)/k\ge\tau\), because the matrix in parentheses dominates \(L/2\) and kills \(\mathbf1\). The subsequent contractions preserve that gain.

\subsection{Obtain a list that defeats all tests}\label{obtain-a-list-that-defeats-all-tests}

Seed the list with basis decompositions of \(x\pm(e_i-e_n)/(2N)\) for \(i<n\). These are feasible by the slack and positivity assumptions. Linear optimization over bases is greedy, so the same separation and recovery argument as (8) gives polynomial lists. In the zero-sum space the convex hull of the seeded \(z_X\) contains a ball about zero of radius \(\rho=1/(2nN)\), by expanding in \(e_i-e_n\) and bounding the sum of absolute coefficients.

Use the rational ellipsoid method on the test variables in their affine space. Impose \(U\succeq0\), \(\|g\|_2\le R=10n/\rho\) and the inequalities

\[            g^\top z_X+\operatorname{tr}(U Y_X)\le\tau/2
                       \quad\text{for all bases }X .\]

Cut first on the norm and semidefinite constraints. Otherwise use (12), keeping every generated basis. We use the standard ellipsoid volume guarantee in rational affine coordinates. A norm constraint admits the radial cut. A failed semidefinite test gives a rational vector of negative quadratic form by symmetric elimination and hence a linear cut. Neither test requires evaluating an irrational eigenvalue.

After polynomially many steps, the list must admit a law with

\[             \mathbb E z_X=0,\qquad
             \mathbb E Y_X\succeq (\tau/4)P_0 .              \tag{13}\]

Indeed if not, strictly separate the finite convex hull of \((z_X,Y_X)\) from the closed set \((0,(\tau/4)P_0+K)\), where \(K\) ranges over positive semidefinite matrices on the zero-sum space. The matrix part must be positive semidefinite and nonzero, the latter by the seed. Normalize its trace to one. The resulting test scores strictly below \(\tau/4\) everywhere on the list. Since \(\|Y_X\|_F\le 2n\) and the seed contains the radius-\(\rho\) ball in projection, \(\|g\|_2\le(2n+\tau/4)/\rho<R/2\).

Mix this test with \((0,P_0/(n-1))\) in proportion \(\tau/(32n)\) on the latter. The reference score is at most \(2n\), since \(\|P_0/(n-1)\|_F\le1\). Each mixed score is therefore at most \(\tau/4+2n\cdot\tau/(32n)=5\tau/16\). On the zero-sum space all eigenvalues of the new matrix are at least \(\tau/(32n(n-1))\). Since \(\|z_X\|_2\le\sqrt n\), the retained constraints would contain a ball of radius \(\tau/(256n^2)\) in the affine space, contradicting the volume bound. This proves (13) for the list. In these applications an affine ball can be converted to rational free coordinates by Gaussian elimination, losing at most a factor exponential in a polynomial in the input length, by the determinant bound. Only its logarithm enters the iteration count.

\subsection{Find rational probabilities}\label{find-rational-probabilities}

Let \(s\) be the list length. There is a mean-zero mixture giving each entry weight at least \(\rho/(4ns)\). Indeed give the uniform law total mass \(\rho/(4n)\) and correct its mean with the seed. Mix this distribution into the law of (13) with proportion \(\tau/(32n)\). Every coefficient is now at least \(\beta=\rho\tau/(128 n^2s)\) and the matrix still dominates \((\tau/8)P_0\). In the affine space of mass one and mean zero, the desired nonnegative probabilities and positive semidefinite matrix constraint therefore contain a ball of radius \(\min\{\beta/2,\tau/(32ns)\}\). The matrix change under such a perturbation is bounded in Frobenius norm by \(2ns\) times its Euclidean length. Rational ellipsoid feasibility with the same cuts now finds a feasible point exactly. In affine dimension zero check the unique point directly.

\subsection{Remove the restrictions}\label{remove-the-restrictions}

Delete zero coordinates. Split at a tight nonempty proper set using restriction and contraction, just as for (5). The union of independent basis draws from the two parts is a basis. The block diagonal sum of the two covariance bounds is dominated by \(D_x\), by the weighted Cauchy inequality applied to the two block sums. Positive coordinates ensure positive block ranks.

For parallel items merge each class and use its total marginal. These marginals are feasible by projecting any basis decomposition. After solving on the simplification, choose a representative from each selected class independently in proportion to its original marginals. If \(R\) has these probability vectors as columns and \(\bar x\) denotes the class marginals, the covariance of the conditional mean is bounded by \(R D_{\bar x}R^\top\). The mean conditional covariance is \(\operatorname{diag}(x)-R\operatorname{diag}(\bar x)R^\top\). Their sum is \(D_x\). A rank-one instance uses the given marginals as singleton probabilities.

Compress the list from the simple case before returning it. Repeat after each product or single class expansion. In each compression keep a basic decomposition preserving the first and second moments. The list has size at most \(1+n+\binom n2\). To see that rational lengths remain polynomial, products over disjoint subproblems multiply their common denominators. Expansion introduces only the class probability denominators. Each compression multiplies the common denominator by at most a determinant of a zero-one matrix of order \(O(n^2)\). There are only linearly many splits and class eliminations. This proves (1).

\section{A converse using just two coordinates}\label{sec:8}

Which integer allocation systems could admit this variance guarantee? For example, if a system consists of \(1100\) and \(0011\), the mean \((3/4,3/4,1/4,1/4)\) forces the sum of the last two bits to jump from zero to two. Its variance is \(3/4\), greater than its mean \(1/2\). Two coordinates suffice for every obstruction.

\begin{statementblock}{Theorem}{converse}{Local tests characterize the domain}

Let \(K\) be a nonempty lattice polytope in the nonnegative orthant of constant coordinate sum, and let \(\mathcal A=K\cap\mathbb Z^n\). For \(x\in K\) put \(a=\lfloor x\rfloor\) and \(f=x-a\). Define \(D_f=\operatorname{diag}(f)-ff^\top/\sum_i f_i\), with \(D_0=0\). The following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every \(x\in K\) with \(4x\) integral and each set \(J\) of one or two coordinates, there exists a law on \(\mathcal A\) of mean \(x\) with \(\operatorname{Var}(X(J))\le f(J)\). The law may depend on \(J\).
\item
  \(\mathcal A\) consists of all integer bases of an integral polymatroid.
\item
  For every \(x\in K\) there is one law on \(\mathcal A\) of mean \(x\) with \(a\le X\le a+\mathbf1\) and \(\operatorname{Cov}(X)\preceq D_f\).
\end{enumerate}

For rational \(x\) in the second case and an exact rank-value oracle, the third law can be computed with quadratic support in deterministic polynomial time, including the bit length of the rank. No expansion into individual units of capacity is required.

\end{statementblock}

\subsection{A single edge forces a failure}\label{a-single-edge-forces-a-failure}

Assume the first condition. Write an edge as \([v,v+md]\) with \(d\) a primitive integer vector and \(m\) a positive integer. At \(x=v+d/4\) every law of that mean is supported on the edge because it is a face. Thus \(X=v+Td\) with \(T\) a nonnegative integer of mean \(1/4\). Since \(T^2\ge T\), its variance is at least \(3/16\). If the sum of the positive entries of \(d\) is at least two, one or two positive entries have sum \(b\ge2\). For that set \(J\) we obtain

\[        \operatorname{Var}(X(J))\ge3b^2/16>b/4\ge f(J).\]

Hence every edge is parallel to some \(e_i-e_j\). By the edge characterization of integral polymatroid bases, this is the second condition.

\subsection{Round just the remainders}\label{round-just-the-remainders}

Write \(r\) for the normalized nondecreasing integer submodular rank function of the polymatroid. Thus \(K\) is given by \(z\ge0\), \(z(S)\le r(S)\) for all \(S\), and \(z(E)=r(E)\). After reserving \(a\) units and imposing unit upper bounds on the remaining coordinates, use the rank

\[      r'(S)=\min_{T\subseteq E}
                 \{r(T)-a(T)+|S\setminus T|\}.\]

This is nondecreasing, integer and normalized since \(a\) is feasible. It is submodular by taking the union and intersection of minimizers, using submodularity in the pair \((S,T)\) of the displayed expression. Each singleton has rank at most one. Thus \(r'\) is a matroid rank function and each query is a submodular minimization. The residual vector \(f\) is feasible by splitting \(S\) into its part inside \(T\) and the rest. It is a fractional basis by taking \(T=E\) for \(S=E\). Conversely every basis of \(r'\) can be added to \(a\), by taking \(T=S\) for each constraint. Apply (1) to this matroid, or return \(a\) if \(f=0\). Compactness extends existence from rational to real \(x\) within each unit box. This proves the third condition, which implies the first by testing the indicator of \(J\).

Define \(D_x\) by the same formula as \(D_f\). In fact \(D_f\preceq D_x\), since its quadratic form at \(u\) is \(\min_c\sum_i f_i(u_i-c)^2\) and \(f\le x\). Hence the original variance comparison also holds for binary-encoded capacities.

\subsection{Exactly how coarse can the test be?}\label{exactly-how-coarse-can-the-test-be}

Fix an integer \(q\ge2\). In the first condition test only points with \(qx\) integral and allow variance at most \(C f(J)\) for a constant \(C\ge1\). This still characterizes the same polytopes exactly when

\[                          C<2(1-1/q).\]

Indeed use \(x=v+d/q\) on the primitive edge. The variance is at least \(b^2(q-1)/q^2\), while \(f(J)\le b/q\). The common law still passes all tests. Conversely the segment joining \(1100\) and \(0011\) has only its endpoints as lattice points. At an interior grid point with mixing parameter \(t\), a test on two coordinates from the first pair has variance \(4t(1-t)\) and remainder sum \(2t\), giving ratio \(2(1-t)\) if the first endpoint has mass \(t\). The other pair gives \(2t\), singletons give half the corresponding ratio and mixed pairs have zero variance. Hence the segment passes at the cutoff. In particular thirds suffice at \(C=1\) and halves fail. Singletons alone cannot suffice even with every mean tested since every binary system passes them at \(C=1\).

The lattice-point assumption matters. Remove \((1,1,1,1)\) from the nonnegative integer vectors of sum four. The hull remains a simplex. For a given \(J\) of size at most two, take a rounding law for the full simplex. Replace any mass at the missing point by equal masses at its two translates by \(\pm(e_i-e_j)\) using distinct \(i,j\) outside \(J\). This preserves the mean and the test for \(J\). At the missing mean no single law can have zero variance on every coordinate.

\section*{Contributions and review}
The author directed the investigation. OpenAI coding agents developed
the mathematical arguments, compared prior work and drafted the
text. A separate OpenAI agent reconstructed the arguments and
checked two local corrections. There has been no external
refereeing or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}